\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Backtracking in Graph Reflections and Maximal Inversion-Graph Classes},
  pdfauthor={Andres Aguilera}, pdfsubject={Combinatorics (math.CO)}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Av}{\mathrm{Av}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\ct}{\operatorname{ct}}
\newcommand{\ellback}{\ell_{\pm}}
\title{Backtracking in Graph Reflections\\and Maximal Inversion-Graph Classes}
\author{Andres Aguilera\\Independent Researcher\\
  \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}
\date{November 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that there are continuum-many maximal permutation classes on which
cycle type is determined by the inversion graph, and continuum-many for
reflection length, including continuum-many that separate the two
invariance properties. In both cases, the unique maximal class outside
$\Av(4231)$ is $\Av(3421,4312)$. The construction uses inflations of
increasing oscillations and an algebraic reversal of the endpoint blocks.
For edge reflections on arbitrary finite graphs, we give a uniform minor
criterion for backtracking advantage. Its bases are generated by a
terminating recursion, indexed by the saving level and, for mixed moves,
a bound computed from the graph order. A separate perfect-matching
reduction gives a $2^{O(n\log n)}$ decision algorithm. We give explicit
descriptions for forests, connected unicyclic graphs, and all graphs that
benefit with two moves. On clique blow-ups of the five-vertex path,
backtracking helps exactly when all five cliques have odd order. This
shows that advantage is not first-order definable in the adjacency language.
\end{abstract}

\section*{Introduction}

The inversion graph of a permutation records which pairs of entries are
inverted. It retains the number of inversions, but two permutations with
the same inversion graph can have different cycle types or even different
numbers of cycles. Mandrick, Tenner, and Vatter~\cite{MTV} ask when these
statistics are still invariants on a permutation class. Their notion of
edge reflection also raises a question directly on graphs. Starting with a
finite graph, we can delete all its edges by admissible reflections. When
does allowing the inverse of an admissible reflection make this faster?

The two permutation questions begin with a single graph on four vertices.
The permutations $3421$, $4312$, and $4231$ all give the diamond. The first
two have one cycle, while the third has three. Thus any class on which cycle
count is invariant either avoids $4231$ or avoids both $3421$ and $4312$.
The latter branch has a unique maximal class by~\cite{Aguilera}. On the
$4231$ branch, Theorem~\ref{thm:continuum} constructs continuum-many
maximal classes for each invariant, including continuum-many that separate
them. The construction arranges a choice between two inflations at each even
path length. When both endpoint inversions survive in a subpattern, the
distance between their edges recovers the relevant path length. An
algebraic reversal lemma handles the subpatterns that retain just one
endpoint inversion.

For the graph question, measure the saving of a sequence relative to
deleting one edge at a time, in units of two moves. Each saving is
nondecreasing under the minor relation, although
their difference need not. Theorem~\ref{thm:constructive-minors} computes
the two savings by finite lists of minors. A graph benefits precisely when
it reaches a saving level recognized by its mixed list and misses the
direct list for the same level. The lists are generated independently of
the edges of the graph being tested. The key point is that a one-step
predecessor of a minor has a bounded minor witness. This permits an
effective saturation of finite lists, whose termination follows from the
graph minor theorem. A bound on the remaining saving along an optimal
sequence makes the mixed computation finite at every graph order.

The graph sections develop this criterion from concrete cases.
Forests and connected unicyclic graphs have direct descriptions by paths
and contractions. A perfect-matching reduction gives a separate general
algorithm. Finally, clique blow-ups of a single path show why a fixed
local description is insufficient in the language of adjacency: the
answer can depend on the parity of all five clique sizes.

\section{Continuum-many maximal classes in \texorpdfstring{$\Av(4231)$}{Av(4231)}}
\label{sec:continuum}

Write $\ct(\pi)$ for cycle type, $c(\pi)$ for cycle count, and
$\downarrow\pi$ for the principal pattern ideal generated by $\pi$.
Since reflection length is $|\pi|-c(\pi)$, we work with cycle count.
The diamond collision~\cite[Figure~1]{MTV} shows that every invariant class
is contained either in $\Av(4231)$ or in $\Av(3421,4312)$. The latter class
is invariant for both statistics~\cite{Aguilera}, so it is the unique maximal
class for either property outside the former.

\begin{theorem}\label{thm:continuum}
Inside $\Av(4231)$ there are $2^{\aleph_0}$ classes maximal for cycle-type
invariance and $2^{\aleph_0}$ classes maximal for cycle-count invariance.
There are also $2^{\aleph_0}$ classes maximal for cycle-count invariance
that fail cycle-type invariance. All three cardinalities concern maximality
among all permutation classes, and each family includes $2^{\aleph_0}$
infinitely based classes.
\end{theorem}

\subsection{Inflating an increasing oscillation}

Use path order $1,\ldots,L$ for the blocks of an increasing oscillation
with inversion graph a path. More precisely, in position order the blocks
are obtained from path order by exchanging disjoint adjacent pairs
$(2,3),(4,5),\ldots$, and in value order by exchanging $(1,2),(3,4),\ldots$.
The resulting permutation is denoted $P_L$ when all blocks are singletons.
For instance $P_2=21$, $P_3=231$, and $P_4=2413$. The two orders disagree
exactly for adjacent blocks, giving the path as quotient inversion graph.
Restricting to a contiguous subpath gives these orders or interchanges them,
depending on the starting parity. Taking the inverse of a permutation
interchanges the two orders and inverts each internal block permutation.
Reverse-complement reverses both orders and replaces each internal block
by $B^{rc}=\rev\circ B\circ\rev$. Hence, for involution blocks, inversion
and reverse-complement allow either path orientation to be written in the
displayed position and value convention. For an even-length quotient
reorienting the path uses reverse-complement alone. For an odd-length
quotient it also uses inversion. Both operations preserve cycle type.

\begin{lemma}[Reversal of the endpoint blocks]\label{lem:continuum-reversal}
Assume that the interior blocks are increasing and both endpoint blocks
are involutions. Replacing both endpoint blocks by their reverse-complements
preserves the cycle type of the inflated permutation.
\end{lemma}

\begin{proof}
Temporarily label all points in path order, and within each block label
them from left to right. Write $O$ and $E$ for the maps from this labeling to
value and position order, respectively, before applying any internal block
permutation. Each map is a product of disjoint interval exchanges, moving
the elements of each block without changing their order. Write $D=D_1D_L$
for the internal endpoint involutions, extended by the identity off their
respective blocks. The inflated permutation is $ODE^{-1}$.

Let $\rho$ reverse each path block separately and put $D'_i=\rho D_i\rho$.
On the union of two consecutive blocks of sizes $a,b$, the interval
exchange is addition by $b$ modulo $a+b$ and the two separate reversals
act as $x\mapsto a+1-x$ modulo $a+b$, with labels starting at $1$.
It follows that $\rho O\rho=O^{-1}$ and $\rho E\rho=E^{-1}$. Thus
$\rho(ODE^{-1})\rho=O^{-1}D'_1D'_LE$. We compare this permutation with
$(OD'_1D'_LE^{-1})^{-1}=ED'_1D'_LO^{-1}$.

If $L$ is even, both endpoint involutions commute with $E$ because its
interval exchanges leave the endpoint blocks untouched. The two products
are cyclic rotations of each other after using this commutation. If $L$ is
odd, $D'_1$ commutes with $E$ and $D'_L$ commutes with $O$. Then
$O^{-1}D'_1D'_LE=D'_LO^{-1}ED'_1$, whose cyclic rotation is
$ED'_1D'_LO^{-1}$. Cyclic rotation of a product gives a conjugate, and
permutations have the same cycle type as their inverses.
\end{proof}

\subsection{Independent choices at every even path length}

For $m\ge 1$, inflate $P_{2m+2}$ by blocks of size three. Use $132$ at the
first endpoint and $123$ in the interior. At the last endpoint use $132$
for $A_m$ and $213$ for $B_m$. Neither generator contains $4231$. Indeed,
an occurrence using at least three blocks would give a $321$ in the path
quotient. To see this, an intersection with a block is an interval in the
occurrence, and the only two consecutive positions of $4231$ with consecutive
ranks are the middle pair. An occurrence using exactly two blocks would
require a $312$ or a $231$ in one block, since the only two-block splits of
$4231$ have sizes $3+1$ and $1+3$. No block contains either pattern. Each
generator contains $4312$ and $3421$, by using the endpoint inversion at
one end and an increasing pair from its neighboring block, in either case.
The two inversion graphs are isomorphic since $G_{132}\cong G_{213}$.

On block indices the permutation is a single cycle of length $2m+2$.
Indeed $P_L$ is a product containing each adjacent transposition on $[L]$
once. As these transpositions are added, each one joins different components
of the edges used so far and merges their cycles. In the inflation with
equal block sizes, a complete circuit through this cycle acts on the local
indices by the product of the two endpoint involutions. For $A_m$ this
product is the identity, giving three cycles of length $2m+2$. For $B_m$
it is a three-cycle, giving one cycle of length $6m+6$.

For $S\subseteq\mathbb{N}_{\ge 1}$, take $X_m=A_m$ if $m\in S$ and $X_m=B_m$
otherwise, and consider $\bigcup_m\downarrow X_m$. We show that this class
has cycle-type invariance. It suffices to compare connected inversion graphs
because the connected components correspond to direct-sum factors, whose
cycle types combine by multiset union. A connected pattern uses a contiguous
run of nonempty blocks. If it uses only one block, it is $1$ or $21$.
Otherwise each internal inversion in an endpoint block makes triangles with
its neighboring block. The following cases are distinguished by the graph.

\paragraph{No endpoint inversion.}
The graph has no triangles. In particular it has no induced diamond, so
all such patterns are in $\Av(3421,4312)$ and their cycle types are invariant
by~\cite{Aguilera}.

\paragraph{One endpoint inversion.}
All triangles contain the same internal endpoint edge, so no two triangles
are vertex-disjoint. With two or three blocks, the graph has diameter at most
two. The patterns are skew sums of the form
$(\id_a\oplus 21\oplus\id_b)\ominus\id_s$, or their reverse-complements.
For three blocks the outer blocks occupy adjacent intervals in both orders
and together give the first factor up to applying reverse-complement. The
number of triangles determines $s$, and the graph order then determines
$a+b$. Write the displayed skew sum as addition by $s$ modulo its length
composed with $(a+1,a+2)$. Conjugating by a rotation shifts this transposition
while fixing the first factor of the product. Thus all realizations with
the same $a+b,s$ have the same cycle type.

With at least four blocks the graph has diameter at least three. Its unique
edge with adjacent endpoints having identical closed neighborhoods is the
internal endpoint edge. Adjacent vertices from different blocks cannot have
identical closed neighborhoods, since a third block meets exactly one of
their neighborhoods. Starting from the recovered edge, successive distance
layers identify the blocks. An additional vertex from the first block lies
at distance two from the edge and has no neighbor in the third distance
layer. Each vertex of the third block lies at distance two and does have
such a neighbor. This recovers all block sizes. After orienting the path
from the non-increasing endpoint, the only possible change is $132$ versus
$213$ for the block of size three. Lemma~\ref{lem:continuum-reversal}
preserves cycle type under exactly this change, since the other endpoint
is increasing.

\paragraph{Two endpoint inversions.}
There are two vertex-disjoint triangles. Each adjacent pair with identical
closed neighborhoods is an internal endpoint edge. The distance between
the recovered edges is $2m+1$, so the two patterns come from the same $X_m$.
Distance layers from either edge recover the block lengths up to orienting
the path, by the same third-layer test. With the orientation from $X_m$
fixed, an endpoint block is determined by its size: the possibilities are
the internal inversion $21$ and the full block. If the isomorphism preserves
the orientation, the two patterns coincide. If it reverses the orientation,
apply reverse-complement to the second pattern. When both endpoints have
size three, the $A_m$ endpoint pair $(132,132)$ changes to $(213,213)$ and
the $B_m$ pair $(132,213)$ stays the same. When one endpoint has size two,
the remaining block of size three either stays the same or changes to its
reverse-complement. When both sizes are two, both endpoint blocks stay the
same. These comparisons preserve cycle type by
Lemma~\ref{lem:continuum-reversal}.

For either statistic the union of a chain of invariant permutation classes
is again invariant, since any pair in the union already lies in a common
member. Extend the constructed classes to maximal classes by Zorn's lemma.
Every extension avoids $4231$ by the diamond collision. Different choices
of $S$ have different maximal extensions since a common extension would
contain both $A_m,B_m$ for some $m$ and these disagree in cycle count.

\subsection{Separating the invariance properties}

Let $A'_1=(4,6,5,10,11,1,2,3,7,9,8)$ and
$B'_1=(4,6,5,10,11,1,2,3,8,7,9)$ be the subpatterns obtained by deleting
the entry $12$ from $A_1,B_1$. Their inversion graphs are isomorphic, and
their cycle types are $(4,7)$ and $(5,6)$. The finite class
$\downarrow A'_1\cup\downarrow B'_1$ has cycle-count invariance. The script
\texttt{verify\_continuum\_audit.py} checks all $283$ nonempty patterns in
the union using exact graph isomorphism by extension of partial bijections.
Adjoin this finite class to $\bigcup_{m\ge2}\downarrow X_m$. In the connected
case only the two-endpoint-inversion patterns could cause a new conflict.
On the finite side their endpoint edges are at distance three, while on
the infinite side that distance is at least five. The union has cycle-count
invariance and fails cycle-type invariance. The same maximal-extension
argument gives $2^{\aleph_0}$ distinct maximal classes retaining both
properties. There are at most $2^{\aleph_0}$ permutation classes in total,
and only countably many finite bases. This proves
Theorem~\ref{thm:continuum}.

\section{Backtracking on forests}

Mandrick, Tenner, and Vatter~\cite[Question~8.1]{MTV} ask when allowing inverse
edge reflections can shorten a sequence from a graph to the edgeless graph.
Write $\ell_+(G)$ for the distance using forward moves and $\ellback(G)$ for the
distance using forward moves and their inverses, on the fixed vertex set of $G$.
A move on pivot pair $uv$ toggles $uv$ and both edges $ux,vx$ for every vertex
$x$ in a chosen set $X\subseteq V(G)\setminus\{u,v\}$. It is forward if $uv$ is
an edge and every $x\in X$ is adjacent to at least one pivot endpoint. The
inverse move is legal at a nonedge $uv$ when each $x\in X$ is adjacent to at
most one pivot endpoint. By~\cite[Corollary~4.5]{MTV},
$\ell_+(F)=|E(F)|$ for every forest $F$.

\begin{theorem}\label{thm:forest}
Let $F$ be a forest. Then $\ellback(F)<\ell_+(F)$ if and only if $F$ contains a
path on five vertices or at least two of its components have diameter three.
If $F$ contains no path on five vertices and $d$ of its components have
diameter three, then
\[
  \ellback(F)=|E(F)|-2\left\lfloor\frac d2\right\rfloor.
\]
In particular, a tree benefits from backtracking precisely when its diameter
is at least four.
\end{theorem}

\begin{lemma}\label{lem:pivots}
Consider any sequence of edge reflections from $G$ to the edgeless graph, and
let $\mathcal P$ be the component partition of the graph of its pivot pairs.
For $B\in\mathcal P$, let $k_B$ be the number of moves with pivot pair in $B$.
Then $k_B\ge |B|-1$ and $k_B\equiv |E(G[B])|\pmod{2}$. The number of initial
edges between any two distinct blocks of $\mathcal P$ is even.
\end{lemma}

\begin{proof}
The pivot pairs connect each block, giving $k_B\ge |B|-1$. A move with pivot
in $B$ toggles the pivot and two internal edges for each chosen vertex in
$B$. A pivot outside $B$ toggles no edge internal to $B$. This gives the
congruence. For a pair of distinct blocks, every move that affects the edges
between them toggles those edges in pairs, one pair per chosen vertex in the
other block. The terminal graph has no edges, so the initial crossing count
is even.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
First suppose $F$ has no path on five vertices. If $F$ has $t$ components,
choose one center in each star component, including isolated vertices, and
both centers in each diameter-three component. This chooses $t+d$ centers
and every noncenter is a leaf with a unique center as its neighbor.

Take an arbitrary sequence of $k$ moves to the edgeless graph, with pivot
partition $\mathcal P$. If $B\in\mathcal P$ contains no center, it is
independent and has exactly $|B|$ initial edges to the other blocks. By
Lemma~\ref{lem:pivots}, $|B|$ is even, and $k_B$ is even and at least
$|B|-1$. Thus $k_B\ge |B|$ for each such block. There are at most $t+d$
blocks with a center. Summing the lower bounds gives
\[
 k\ge |V(F)|-t-d=|E(F)|-d.
\]
Every move toggles an odd number of edges, so $k\equiv |E(F)|\pmod 2$, and
$k\ge |E(F)|-2\lfloor d/2\rfloor$.

For the upper bound, pair $2\lfloor d/2\rfloor$ of the diameter-three
components and retain a four-vertex path in each. Delete all other edges by
forward moves with empty extra set. For each pair, label the retained paths
$1,2,3,4$ and $5,6,7,8$ in path order. The following two moves replace the
two paths by the path $5,1,2,3,4$ and three isolated vertices. The last two
erase the new path. We write $ab$ for the edge $\{a,b\}$.
\[
\begin{array}{ccll}
\toprule
\text{Direction}&\text{Pivot}& X &\text{Edges after the move}\\
\midrule
\text{Inverse}&16&\{5,8\}&12,15,16,18,23,34,67,68,78\\
\text{Forward}&68&\{1,7\}&12,15,23,34\\
\text{Inverse}&45&\{1,2\}&12,14,23,24,25,34,45\\
\text{Forward}&24&\{1,3,5\}&\varnothing\\
\bottomrule
\end{array}
\]
Each pivot and extra set is legal by the criteria above. This uses four
moves per pair of paths and saves two relative to deleting their six edges.

Finally, if $F$ contains a path on five vertices, delete every edge outside
that path individually. The last two moves in the table erase the path, up
to relabeling, giving $\ellback(F)\le |E(F)|-2$. This is the path shortcut
of~\cite[Figure~9]{MTV}. The desired equivalence follows.
\end{proof}

\section{Backtracking on graphs with cycles}\label{sec:unicyclic}

\subsection{The graphs with a two-move shortcut}

A book is a graph $K_2\vee\overline K_r$ for $r\ge0$. Its two distinguished
vertices are called the spine. Books and isolated vertices are exactly the
graphs that can be erased in one reflection~\cite[Observation~6.1]{MTV}.

\begin{theorem}\label{thm:two-moves}
The graphs with $\ellback(G)=2<\ell_+(G)$ consist, up to isolated vertices,
of two complete bipartite graphs $K_{2,s}$ and $K_{2,t}$, $s,t\ge1$, joined
at one common vertex from their parts of size two. Every such graph has
$\ell_+(G)=4$.
\end{theorem}

\begin{proof}
Reverse a two-move sequence from $G$ to the empty graph. Its first move
constructs a book. If the second constructs $G$ by an inverse move, then
$\ell_+(G)\le2$. Thus consider a forward reflection on a book. Pivoting on
its spine leaves a $K_{2,r'}$, which clears in at most two forward moves.
Indeed, on a nonempty $K_{2,r'}$ pivot on one edge and transfer the other
neighbors of its endpoint from the part of size two. The result is a book.

Otherwise the pivot consists of a spine vertex $u$ and a page $a$. Write
$v$ for the other spine vertex. Every other page either keeps its edge to
$u$ or has that edge transferred to $a$, and retains its edge to $v$. If
$v$ is unselected, the resulting two bundles are books with spines $uv$
and $av$, so they clear in two forward moves. If $v$ is selected, the spine
edges and the pivot edge disappear, leaving the two bipartite bundles in
the statement. A zero-size bundle again gives $\ell_+(G)\le2$.

For $s,t\ge1$, this graph is connected on $s+t+3$ nonisolated vertices
and has $2(s+t)$ edges. A forward move on a triangle-free graph removes
one edge and can isolate only a pivot endpoint. It cannot isolate both
endpoints unless the pivot edge was a component by itself. A book with
$2(s+t)-1$ edges has $s+t+1$ nonisolated vertices, so a forward move cannot
take the displayed graph to such a book. Clearing the two bundles separately
takes four forward moves. These bounds, parity, and the reversed book
construction give the stated two distances.
\end{proof}

\subsection{Connected unicyclic graphs}

An arm of length $j$ is a path of $j$ edges attached at one of its ends.
Arms in the same row below have no common off-cycle vertices.

\begin{theorem}\label{thm:unicyclic}
A connected unicyclic graph benefits from backtracking if and only if it
can be reduced to one of the following graphs by contracting bridges or
contracting edges on a cycle of length at least four.
\begin{center}
\begin{tabular}{cl}
\toprule
Cycle & Attachments\\
\midrule
$C_7$ & None\\
$C_6$ & One leaf\\
$C_5$ & Two leaves at one vertex and one leaf at another\\
$C_4$ & An arm of length two\\
$C_4$ & Two leaves at each of two opposite vertices\\
$C_3$ & An arm of length four\\
$C_3$ & An arm of length three and a leaf on the cycle\\
$C_3$ & Two arms of length two\\
$C_3$ & A bridge to the middle vertex of an off-cycle $P_5$\\
$C_3$ & An arm of length two, a leaf at its root, and two leaves at\\
      & a different cycle vertex\\
\bottomrule
\end{tabular}
\end{center}
Both placements of the C$_5$ attachments up to symmetry, and both
placements of the last leaf or last arm in the relevant C$_3$ rows, are
included. A bare C$_6$ does not benefit.
\end{theorem}

\begin{proof}
For every connected unicyclic graph on $n$ vertices,
$\ell_+(G)=n-2$ by~\cite[Corollary~4.4]{MTV}. Each of the stated contractions
can be implemented with one forward move, leaving an isolated vertex.
To contract $uv$ onto $u$, select all neighbors of $v$ other than $u$.
There is no common neighbor because the edge is not in a triangle.
The move transfers those neighbors to $u$. All resulting nonisolated
vertices form a connected unicyclic graph. Thus if the contracted graph
admits a shortcut, so does the original. Extra isolated vertices may be
left alone. Table~\ref{tab:unicyclic} gives witnesses for all the listed
graphs.

For the converse, take a graph that cannot be reduced to any listed graph.
If its cycle has length at least seven it reduces to $C_7$. A length-six
cycle with any attachment reduces to $C_6$ with a leaf. For the remaining
bare $C_6$, a shortcut would have length two by parity, but it is not one
of the graphs in Theorem~\ref{thm:two-moves}.
For a cycle of length four or five, any branch of depth at least two gives
the listed $C_4$ with an arm after contractions. The remaining attachments
are individual leaves.

If the cycle is a triangle, no off-cycle branch has depth at least four.
There is at most one branch from the cycle with depth at least two, since
two yield the two-arm graph. If that branch has depth three, there are no
other branches from cycle vertices, by the row with a three-edge arm and
a cycle leaf. Let $v$ be the first off-cycle vertex of that branch. If
two of its children have children of their own, the off-cycle graph has a
$P_5$ with middle vertex $v$, giving the listed bridge to the middle of
$P_5$. Consequently, after deleting the original leaves the core $H$ is a cycle
of length three, four, or five, or a triangle with an attached path of
length one or two. In the last case leaves are attached only to the two
off-cycle vertices of $H$.

Consider a sequence of $k$ reflections and its pivot partition as in
Lemma~\ref{lem:pivots}. A block without a core vertex contains only leaves
and has even size by the crossing parities. It therefore takes at least
as many moves as it has vertices. For any other block, the bound is its
size minus one, increased by one if internal edge parity requires it.
Call a block \emph{unpenalized} if this increase is zero. If there are $h$
unpenalized blocks, the sum of the parity-adjusted bounds is $n-h$.
It has the same parity as the initial edge count $n$, since all interblock
edge counts are even. A shortcut requires $k\le n-4$, so $h$ is even and
at least four.

We describe the parity tests on the blocks containing core vertices. If
a leaf is placed in a different core block from its neighbor, draw an
arc from its neighbor's block to its own block. Work modulo two, so each
arc records an odd number of such leaves and requires one available leaf
at its source. Between two blocks with an odd number of core edges, the
arcs give exactly one direction. Between two blocks with even core crossing
count, they give either no arcs or a reciprocal pair. A core block with
$r$ core vertices and $e$ internal core edges is unpenalized if and only if
its incoming arc count is $r-1-e$ modulo two. Indeed, leaves in their
neighbor's block contribute equally to size and edge count, while foreign
leaves in the block contribute only to size. A block without core has even
crossing count to each other block and affects none of these conditions.

\paragraph{Four- and five-cycles with leaves.}
When four core blocks have odd crossings forming a four-cycle, and all
four require even incoming counts, two opposite blocks must each supply
at least two leaves. Without reciprocal arcs the cycle has two opposite
sources of outdegree two, because all indegrees are even. If there is a
reciprocal pair on a diagonal, both its endpoints have odd incoming count
from the cycle, hence one outgoing cycle arc and the outgoing diagonal arc.
This proves the assertion and excludes the remaining $C_4$ case, for which
all four core blocks would be singletons.

For $C_5$ the absence of the listed attachment means either that only one
cycle vertex has leaves or that each has at most one. If the five core
vertices are in distinct blocks, all five cycle edges require arcs. One
source cannot cover these edges. With at most one leaf at each vertex, all
five must be used for the cycle, so it is directed cyclically. Its blocks
all have odd incoming count, ruling out $h\ge4$. If two adjacent vertices
are in a common block, the odd crossings form a four-cycle and all four
blocks require even incoming counts. The preceding four-cycle argument
would require two blocks that each supply two leaves, impossible in both
attachment cases. Finally, if two nonadjacent vertices are merged, the odd
crossings form a triangle and one isolated core block. The merged block
belongs to the triangle and requires odd incoming count. The other three
blocks require even incoming counts. One source cannot cover the triangle.
With at most one leaf per cycle vertex, the isolated block has at most
one available leaf and can have no reciprocal arc because its incoming
count must be even. The triangle would then have indegrees $1,0,2$, with
its source a singleton needing two leaves. This is also impossible.

\paragraph{Triangular cores.}
The core cannot be a bare triangle, since $h\ge4$. For a triangle with one
off-cycle core vertex $v$ at root $r$, all four blocks must be singleton on
the core and have even incoming counts. Let $a,b$ be the other cycle
vertices. The only possible reciprocal arcs are on $va$ and $vb$. If
there are none, the bridge arc points from $v$ to $r$, so the triangle has
indegree one at $r$ and indegrees zero and two at $a,b$. Thus $r$ supplies
one leaf and one of $a,b$ supplies two. If one reciprocal pair occurs, say
on $va$, the bridge arc points from $r$ to $v$, and $a$ has one outgoing
triangle arc in addition to its reciprocal arc. If both reciprocal pairs
occur, the bridge points from $v$ to $r$, and the triangle has one outgoing
arc at each vertex. In each case $r$ supplies a leaf and some other cycle
vertex supplies two leaves. Since $v$ is a nonleaf off-cycle core vertex,
it also has at least one leaf. This is the last graph in the list after
contracting unused leaves.

For a triangle with two off-cycle core vertices, only these two vertices
have leaves. Five singleton core blocks cannot cancel any triangle edge.
With four core blocks the only possibility is to merge two triangle
vertices. Any other merge leaves an uncanceled edge between distinct
triangle blocks that have no source of leaves. After the merge, the block
containing the root of the attachment receives an incoming arc from the
first off-cycle core vertex. It cannot receive any other arcs, since all
other crossings with that block are even and it has no leaves to supply
a reciprocal pair. Its internal core has $r-1$ edges, so it requires even
incoming count to be unpenalized. This rules out four unpenalized blocks.
All possibilities without a reduction to the list have been excluded.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cll}
\toprule
Cycle & Additional edges & Moves in order\\
\midrule
$C_7$ & $\varnothing$ & $03^-(4),25^-(013),05^+(12346)$\\
$C_6$ & $06$ & $15^-(236),06^+(15),35^+(124)$\\
$C_5$ & $05,06,17$ & $35^-(01),13^+(0245),67^-(04),47^+(016)$\\
$C_5$ & $05,06,27$ & $17^-(45),15^+(07),26^-(1347),46^+(01237)$\\
$C_4$ & $04,45$ & $25^-(013),05^+(1234)$\\
$C_4$ & $04,05,26,27$ & $46^-(01),16^+(024),57^-(03),37^+(025)$\\
$C_3$ & $03,34,45,56$ & $01^+(2),06^-(34),46^+(035)$\\
$C_3$ & $03,34,45,06$ & $01^+(2),56^-(34),36^+(045)$\\
$C_3$ & $03,34,45,16$ & $01^+(23),56^-(34),36^+(145)$\\
$C_3$ & $03,34,05,56$ & $01^+(2),46^-(03),06^+(345)$\\
$C_3$ & $03,34,15,56$ & $01^+(23),46^-(13),16^+(345)$\\
$C_3$ & $03,34,45,36,67$ & $01^+(2),03^+(),57^-(34),37^+(456)$\\
$C_3$ & $03,04,15,16,37$ & $24^-(56),25^+(14),67^-(0124),07^+(12346)$\\
\bottomrule
\end{tabular}
\caption{Shortcuts for Theorem~\ref{thm:unicyclic}. The cycle uses labels
$0,\ldots,g-1$ in cyclic order. A move $uv^{\pm}(X)$ has pivot $uv$, direction
$\pm$ and the indicated extra vertices. Each sequence has length $n-4$.}
\label{tab:unicyclic}
\end{table}

\subsection{A rank bound for arbitrary graphs}

Let $A_G$ be the adjacency matrix over $\mathbb F_2$. A reflection adds the
alternating matrix $ab^{\mathsf T}+ba^{\mathsf T}$ with $a=e_u+\mathbf{1}_X$
and $b=e_v+\mathbf{1}_X$. The columns of this matrix lie in the span of
$a$ and $b$. By subadditivity of rank,
\[
  \ellback(G)\ge \tfrac12\operatorname{rank}_{\mathbb F_2}(A_G).
\]
This bound holds in either direction and is attained on $P_5$ and
$P_4\sqcup P_4$. Lemma~\ref{lem:pivots} gives different restrictions because
it counts the pivots inside blocks and imposes even crossings between them.

\begin{proposition}[Partition bound for arbitrary graphs]\label{prop:partition}
Let $\mathcal{P}$ range over partitions of $V(G)$ with even edge counts
between distinct blocks. Write $\delta_B=0$ if $|E(G[B])|\equiv |B|-1\pmod2$,
and $\delta_B=1$ otherwise. Then
\[
  \ellback(G)\ \ge\ \min_{\mathcal{P}}\ 
       \sum_{B\in\mathcal{P}}\bigl(|B|-1+\delta_B\bigr).
\]
This minimum is the exact distance when the admissibility of moves is
ignored and any pivot and extra set can be used.
\end{proposition}

\begin{proof}
The lower bound is Lemma~\ref{lem:pivots}. Fix one qualifying partition.
In each block choose the edges of a spanning star as pivots, together with
one repeated pivot if $\delta_B=1$. A singleton never needs a repeated
pivot. The pivot-only toggles have the correct parity inside every block
and between every pair of blocks. It remains to express any required
even-parity correction on each set of edge positions using extra-vertex
toggles.

Connect two edge positions by an auxiliary edge if they differ by replacing
one endpoint along a spanning-star edge, with the other endpoint fixed.
This auxiliary edge corresponds to selecting that fixed endpoint as an
extra vertex. For edge positions crossing between two blocks, the auxiliary
graph is the Cartesian product of the two stars and is connected. For
positions within a single block, each position $xy$ avoiding the star
center $z$ is joined to both $xz$ and $yz$. This auxiliary graph is also
connected when the block has at least two vertices. In a connected graph,
toggling both endpoints of its edges spans all even subsets of vertices:
pair the elements of a subset and use the edge toggles along a path for
each pair. Thus the extra-vertex toggles realize the required corrections.
They can be assigned to the chosen occurrences of their pivots, since
unrestricted toggles commute. This attains the bound.
\end{proof}

The admissibility restriction still matters. On $C_6$ the unrestricted
minimum is two, as seen by putting the three alternating vertices into a
single block and leaving the others singleton. Its mixed admissible
distance is four by Theorem~\ref{thm:two-moves} and the forward bound.

\section{A perfect-matching criterion for arbitrary graphs}
\label{sec:matching}

For a finite simple graph $G$ with vertex set $V$, write $m=|E(G)|$ and
let $U=|V|-\kappa(G)-q(G)$, where $\kappa(G)$ is the number of components
and $q(G)$ is the number of components containing a cycle. By
\cite[Corollary~5.2]{MTV}, $\ell_+(G)\le U$, and clearly $U\le m$.

A \emph{signed pivot word} $w$ of length $k$ is an ordered list of $k$
unordered pairs from $\binom V2$, each assigned sign $+$ or $-$. Repetitions
are permitted. We construct a graph $M(G,w)$ solely from the initial edges
and the word. Its construction uses $O(k|V|)$ vertices and edges, apart
from reading the initial graph. The distinction between forward and mixed
sequences will be whether negative signs are allowed in the word.

\subsection{Construction of the matching graph}

For each letter with pivot $uv$ and each $x\in V\setminus\{u,v\}$, create
four vertices, the input and output ports for the edge positions $ux,vx$.
Inside this group put all four edges between an input port and an output
port. For a positive letter put one additional edge joining the two inputs.
For a negative letter instead join the two outputs. We call these five
edges the internal edges of the group.

For each edge position $ab\in\binom V2$, consider the events in the word
concerning that position. The position appears in exactly one group at
any step where exactly one pivot endpoint lies in $\{a,b\}$. If the pivot
is $ab$ itself, there is no group for that position at that step. Instead,
split its timeline at this event and give the preceding interval terminal
bit $1$ and the following interval initial bit $0$ for a positive letter.
For a negative letter use terminal bit $0$ and initial bit $1$. The initial
bit of the whole timeline is $1$ exactly when $ab\in E(G)$, and its terminal
bit is $0$.

In each interval between splits, join the output port of each occurrence
of the position to the input port of its next occurrence in that interval.
For a nonempty interval, attach a separate new degree-one vertex to its
first input port if the interval's initial bit is $0$, and to its last
output port if its terminal bit is $0$. A boundary bit of $1$ adds no edge.
An interval with no occurrences requires equal boundary bits. If any such
pair of bits disagrees, define $M(G,w)$ to be a single isolated vertex.
This completes the construction. The graph of order zero is considered to
have a perfect matching.

\begin{theorem}[Fixed-word realizability]\label{thm:matching-word}
The graph $M(G,w)$ has a perfect matching if and only if edge reflections
with the prescribed pivots and signs can empty $G$.
\end{theorem}

\begin{proof}
A port matched internally represents bit $1$. A port matched by an edge
outside its group represents bit $0$. Each port is incident to at most
one edge outside its group. Therefore an edge linking successive ports
makes the two bits agree. If the edge is in the matching both bits are
$0$, while if it is absent both ports must be matched internally. At a
boundary, a degree-one vertex forces bit $0$, and the absence of any
external edge forces bit $1$.

In one group, the subset of ports with bit $1$ must admit a perfect
matching using internal edges. The allowed subsets are the empty set,
all four ports, any input-output pair, and the same-side pair on the
side indicated by the sign. For a positive letter this gives exactly
the following transitions on the two edge bits:
\[
  00\to00,\qquad 11\to11,\qquad 11\to00,\qquad
  i\to j\quad(i,j\in\{01,10\}).
\]
For a negative letter reverse all arrows. These are precisely the choices
for whether to toggle both edges at the extra vertex. With positive sign,
selection requires at least one input edge. With negative sign, selection
is legal exactly when the two input edges are not both present, since the
reverse forward move must be admissible. The split at a pivot checks and
updates the pivot bit itself. Thus a perfect matching yields the full legal
sequence by taking exactly those extras whose pair changes.

Conversely, a legal sequence gives bits at all ports. Include each wire
edge with common bit $0$ and each forced boundary edge. In every group,
the legal transition leaves one of the listed subsets of ports to be
matched internally. Choose an internal matching for each of them. These
choices cover every vertex exactly once.
\end{proof}

\begin{proposition}[Symmetric exchange for a prescribed word]
\label{prop:matching-exchange}
Fix $V$ and a signed pivot word $w$. Suppose $w$ can empty both $(V,A)$ and
$(V,B)$, and let $e\in A\mathbin{\triangle}B$. There is another
$f\in A\mathbin{\triangle}B$ such that $w$ can also empty both graphs with
edge sets $A\mathbin{\triangle}\{e,f\}$ and $B\mathbin{\triangle}\{e,f\}$.
\end{proposition}

\begin{proof}
For each edge position whose first interval has no occurrences, feasibility
fixes its initial bit. For the other positions $ab$, put a labeled initial
leaf $b_{ab}$ in the construction regardless of the initial graph. This
gives a fixed graph depending only on $w$. For each feasible initial edge
set, its matching graph is obtained by deleting precisely those labeled
leaves whose positions are initially edges. Indeed deleting an initial
leaf forces bit $1$, whereas retaining it forces bit $0$.

Take perfect matchings for $A$ and $B$ in their respective induced graphs
and superimpose them in the fixed graph. Their symmetric difference is a
union of alternating paths and cycles, and $b_e$ is an endpoint of a path.
The other endpoint has label $b_f$ with $f\in A\mathbin{\triangle}B$.
Exchanging the two matchings along that path toggles which matching covers
each endpoint and keeps all internal vertices matched in both. This gives
perfect matchings for the two claimed edge sets.
\end{proof}

\subsection{The general criterion}

\begin{lemma}[Forward lengths have no parity gaps]\label{lem:forward-lengths}
The lengths of all forward sequences emptying $G$ are
$\ell_+(G),\ell_+(G)+2,\ldots,m$.
\end{lemma}

\begin{proof}
A forward step with $r$ selected common neighbors removes $1+2r$ edges.
Choose any $j$ of these common neighbors. Before the step, individually
delete both edges from each chosen neighbor to the pivot endpoints, taking $2j$
forward steps with empty extra sets. Then perform the original step with
those $j$ extras omitted. The net effect is identical and uses $2j$ more
steps. Starting with a shortest sequence, the sum of its values of $r$ is
$(m-\ell_+(G))/2$. Distributing any desired increase among these values
gives all lengths in the claimed interval. Every reflection changes the
edge count by an odd number, which excludes the other parity.
\end{proof}

\begin{theorem}[Characterization by perfect matchings]\label{thm:matching-advantage}
Let $G$ be any finite simple graph. The following criterion is necessary
and sufficient for $G$ to benefit from backtracking. For some integer $k$
with $0\le k\le U-2$:
\begin{enumerate}
\item at least one signed pivot word $w$ of length $k$ gives a graph
      $M(G,w)$ with a perfect matching;
\item every all-positive pivot word $w'$ of that same length gives a
      graph $M(G,w')$ without a perfect matching.
\end{enumerate}
Equivalently, the matching test for each word can be written solely in
terms of vertex deletions from the constructed graph: for each vertex
set $S$, the number of odd components of $M(G,w)-S$ must be at most $|S|$.
\end{theorem}

\begin{proof}
If backtracking helps, choose $k=\ell_{\pm}(G)$. Parity gives
$k\le\ell_+(G)-2\le U-2$, and Theorem~\ref{thm:matching-word} gives both
conditions. Conversely, the first condition gives a mixed sequence of
length $k$, so $k\equiv m\pmod2$. Since $k\le U-2\le m$, if a forward
sequence of length at most $k$ existed, Lemma~\ref{lem:forward-lengths}
would give one of length exactly $k$. This would contradict the second
condition by Theorem~\ref{thm:matching-word}. The last assertion is Tutte's
perfect-matching theorem~\cite{Tutte}.
\end{proof}

The criterion applies to disconnected graphs on their full vertex set,
so a word may use pivots that connect distinct initial components. For a
connected graph with at least one cycle it suffices to use $k\le |V|-4$.
For example, on vertices $0,\ldots,6$ the graph with edges
$01,02,03,04,06,12,14,15,23$ has cyclomatic number three. The criterion at
$k=3$ accepts the word $(02^+,56^-,45^+)$, realized by extra sets
$\{1,3\},\{0,4\},\{0,1,6\}$, and rejects all all-positive words. This graph
has $\ell_{\pm}=3$ and $\ell_+=5$, since a one-step sequence would automatically
be forward and parity excludes lengths two and four.

With a polynomial-time general-graph matching algorithm~\cite{Edmonds},
each word is tested in polynomial time in $|V|+k$. On $n$ vertices there
are at most $(2\binom n2)^k$ signed words of length $k$. Both distances,
and hence the advantage criterion, can therefore be evaluated in
$2^{O(n\log n)}$ time by testing words up to the forward upper bound.
The procedure has no search over intermediate adjacency matrices or extra
sets. The reference verifier checks the construction against literal
reflections for every graph on four vertices and every signed word of
length at most three, as well as several larger examples. It uses a simple
exact matcher for these small tests. The running time above uses a
polynomial-time matching algorithm.

\subsection{A reduction for a prescribed move budget}

\begin{proposition}\label{prop:matching-budget}
For a move budget $k$, deciding whether $G$ can be emptied in at most $k$
steps, with or without inverse moves, takes $2^{O(k^2)}|V|^{O(1)}$ time.
The criterion also works for exactly $k$ steps.
\end{proposition}

\begin{proof}
Every initial edge must meet a pivot endpoint, as its bit could otherwise
never change. Thus a sequence of at most $k$ steps gives a vertex cover of
size at most $2k$. A cover of this size can be found or ruled out by
branching on the two endpoints of any uncovered edge.

Fix such a cover $C$. Vertices outside $C$ form an independent set, and
those with the same neighborhood in $C$ are exchangeable under graph
automorphisms. Keep at most $2k+1$ vertices from each such class. Any
sequence of length at most $k$ uses at most $2k$ pivot endpoints, so an
automorphism can move all endpoints into the retained graph. Restricting
the extra sets then gives the same sequence on this induced subgraph.

Conversely, a sequence on the retained graph leaves at least one retained
vertex unused as a pivot endpoint in each truncated class. Extend each
extra set to include every omitted vertex from that class precisely when
it includes this representative. The omitted vertices then have the same
adjacencies to pivot endpoints as their representative at each step, so
all extra choices are legal. Edges between vertices that are never pivot
endpoints stay fixed. An omitted vertex has no such edge to a retained
vertex, because its representative would have had the same edge and the
sequence ends with an empty retained graph. Edges between omitted vertices
are absent since they lie outside the cover. This lifts the sequence with
its signs and length unchanged.

The retained graph has at most $2k+(2k+1)2^{2k}$ vertices. Enumerating the
words on this graph and applying Theorem~\ref{thm:matching-word} has the
stated running time.
\end{proof}

\section{Structural constraints on a classification}\label{sec:structural}

Write $s_*(G)=(|E(G)|-\ell_*(G))/2$ for the saving of a forward ($*=+$)
or mixed ($*=\pm$) sequence. These are nonnegative integers. Backtracking
helps exactly when $s_\pm(G)>s_+(G)$.

\subsection{Minor monotonicity and the saving levels}

\begin{proposition}\label{prop:minor-saving}
If $H$ is a minor of $G$, then $s_*(H)\le s_*(G)$ for both choices of $*$.
\end{proposition}

\begin{proof}
Deleting an edge is a single forward reflection. Deleting a vertex can
be performed by deleting its incident edges and then leaving it isolated.
To contract an edge $uv$ onto $u$, first delete $vx$ for each common
neighbor $x$ of $u,v$. Then reflect on $uv$, selecting every remaining
neighbor of $v$ other than $u$. This transfers its remaining edges to $u$
and leaves $v$ isolated. The number of moves is one plus the original number
of common neighbors, exactly the number of edges lost in the simple
contraction. Consequently any sequence of minor operations takes precisely
$|E(G)|-|E(H)|$ forward moves by these constructions, leaving additional
isolated vertices if necessary. A sequence for $H$ extends to that graph
by omitting the additional vertices from every extra set. Thus
$\ell_*(G)\le |E(G)|-|E(H)|+\ell_*(H)$.
\end{proof}

\begin{theorem}\label{thm:minor-levels}
For each $j\ge1$ there are finite graph families $\mathcal{F}_j^+$ and
$\mathcal{F}_j^\pm$ with the following property. A graph $G$ benefits from
backtracking if and only if for some $j\in\{1,\ldots,\beta(G)+1\}$ it contains
a minor from $\mathcal{F}_j^\pm$ and contains no minor from $\mathcal{F}_j^+$.
Here $\beta(G)$ is its cyclomatic number. For $j\ge2$ each member of either
family has cyclomatic number at most $2j-2$.
\end{theorem}

\begin{proof}
For each $j$ take the minor-minimal graphs at saving at least $j$.
Proposition~\ref{prop:minor-saving} shows that these generate the upper
level sets. They form an antichain, so their number is finite by the graph
minor theorem of Robertson and Seymour~\cite{RobertsonSeymour}. The forward
saving is bounded by $\beta(G)$ by~\cite[Theorem~4.2]{MTV}, so the relevant
inequality $s_\pm(G)\ge j>s_+(G)$ only requires the stated levels. Finally,
if $\beta(H)\ge 2j-1$ and $j\ge2$, deleting a nonbridge edge leaves
cyclomatic number at least $2j-2$ and at least one cyclic component.
The bound $2s_+(G)\ge\beta(G)+q(G)$ of~\cite[Theorem~5.3]{MTV} gives
forward saving at least $j$ after that deletion. This contradicts
minimality for either level set.
\end{proof}

At the first level, $\mathcal{F}_1^+=\{K_3\}$ and
$\mathcal{F}_1^\pm=\{K_3,P_5,P_4\sqcup P_4\}$. The cyclic case uses $K_3$
and the forest case is Theorem~\ref{thm:forest}. At the second forward
level, $s_+(G)\ge2$ exactly when $\beta(G)\ge2$. This follows from the
lower bound $2s_+\ge\beta+q$ and the upper bound $s_+\le\beta$. Accordingly,
$\mathcal{F}_2^+$ consists of the diamond, two triangles sharing one
vertex, and two disjoint triangles. To see this, retain either two cyclic
components or a connected subgraph of cyclomatic number two. Stripping
leaves from the latter leaves a core with one vertex of degree four or
two of degree three, with all other vertices of degree two. These cores
are two cycles meeting at one vertex, a theta graph, or two cycles joined
by a path. They reduce to the three stated graphs by edge deletion and
contraction. Each resulting graph loses cyclomatic number under any proper
minor operation.

Theorem~\ref{thm:minor-levels} gives an existence statement for these
families. Section~\ref{sec:minor-criterion} constructs the direct families
and order-indexed mixed families that give an explicit minor test.

\begin{proposition}\label{prop:induced-levels}
For any fixed $j\ge1$, $s_\pm(G)\ge j$ is characterized by containment of
one of finitely many induced subgraphs.
\end{proposition}

\begin{proof}
A graph containing a path on $5j$ vertices contains $jP_5$ as a subgraph.
That disjoint union has mixed saving at least $j$ by clearing each path
in two moves. The induced subgraph on those $5j$ vertices also has saving
at least $j$ by Proposition~\ref{prop:minor-saving}. Thus an induced-minimal
graph at level $j$ either has at most $5j$ vertices or has no such path.

A depth-first search forest of a graph with no path on $5j$ vertices has
height at most $5j-1$ when height counts vertices. Every graph edge joins
an ancestor and a descendant. For such a fixed height $h$, label each
vertex of the forest by the set of depths of the ancestors to which it
is adjacent in the graph. These labels range over a finite alphabet.
The labeled forests of height at most $h$ are well-quasi-ordered by
embeddings preserving roots, parent relations, and labels. This follows
by induction on $h$: order the children arbitrarily and apply Higman's
lemma~\cite{Higman} to the lists of child subtrees. At the forest level
apply it to the list of rooted components. These embeddings induce
induced-subgraph embeddings, since they preserve depths, ancestor
relations, and incomparability. There can therefore be only finitely
many induced-minimal graphs at the level.
\end{proof}

For comparison, no positive forward level has a finite induced basis.
The disjoint union of $j$ cycles has forward saving exactly $j$, and any
proper induced subgraph breaks at least one of the cycles, reducing its
forward saving. Taking arbitrarily long cycles gives infinitely many
induced-minimal graphs at that level.

\subsection{A kernel obstruction to achieving the rank bound}

\begin{proposition}\label{prop:kernel-partition}
Let $A$ be the adjacency matrix of $G$ over $\mathbb F_2$. Partition its
vertices by agreement on all vectors in $\ker A$, so $u,v$ lie in the
same part if $z_u=z_v$ for all $z\in\ker A$. Split each part into the
connected components of its induced subgraph. If any two of the refined
blocks have an odd number of edges between them, then
$\ell_+(G)>\operatorname{rank}(A)/2$.
\end{proposition}

\begin{proof}
A sequence achieving half the rank must drop the rank by two at every
step. Write $A_i=A_{i+1}+B_i$ for one such step. The inclusion
$\operatorname{im} A_i\subseteq\operatorname{im} A_{i+1}+\operatorname{im} B_i$
is equality since the dimensions on the right sum to $\operatorname{rank} A_i$.
Thus $\ker A_i\subseteq\ker A_{i+1}$ by symmetry, and the image of $B_i$
lies in the image of $A_i$. For a step with pivot $uv$ and extras $X$, its
image contains $e_u+e_v$, the sum of $e_u+\mathbf1_X$ and
$e_v+\mathbf1_X$. Every pivot therefore lies in an original part since
all initial kernel vectors still lie in the kernel before the step.

In a forward sequence these pivots actually lie within the refined blocks.
Inductively there are no edges between distinct original components of a
single part. A pivot in that part must then lie in one component, and extras
from another component of that part have no neighbor in the pivot and are
ineligible. Pivots in a different part do not alter edges internal to the
first part. Consequently each step changes the number of edges between
any two refined blocks by an even number. Odd initial parity therefore
prevents the final graph from being empty.
\end{proof}

\begin{proposition}\label{prop:contraction-counterexample}
Even on connected graphs of cyclomatic number three, backtracking
advantage is not preserved under reversing a contraction that preserves
the cyclomatic number.
\end{proposition}

\begin{proof}
Let $G$ have vertices $0,\ldots,7$ and edges
\[
   02,03,06,07,12,14,15,17,23,47.
\]
Contract $07$, which belongs to no triangle, onto $0$. This gives the graph
$H$ on $0,\ldots,6$ with edges $01,02,03,04,06,12,14,15,23$.
Both graphs are connected, with $\beta=3$. We use the move notation of
Table~\ref{tab:unicyclic}. The following sequences erase the respective
graphs:
\[
\begin{array}{ll}
 G:&02^+(367),\ 15^+(247),\ 26^+(57),\ 57^+(46),\\
 H:&02^+(13),\ 56^-(04),\ 45^+(016).
\end{array}
\]
The adjacency matrix of $G$ is nonsingular. In the kernel equations the
rows of leaves $5,6$ first give $z_1=z_0=0$. Then rows $3,4,7,2,0,1$
successively give $z_2,z_7,z_4,z_3,z_6,z_5=0$. The rank bound now gives
$\ell_+(G)=\ell_\pm(G)=4$.

The kernel for $H$ is spanned by the indicator vector of $\{4,5,6\}$.
Indeed rows $5,6,3,2$ force $z_1=z_0=z_2=z_3=0$, and rows $0,1$ then
give $z_4=z_6=z_5$. In the refined partition of
Proposition~\ref{prop:kernel-partition}, $\{5\}$ has one edge to the
block $\{0,1,2,3\}$. Thus forward moves cannot attain the rank bound
of three. The parity of $|E(H)|$ and the upper bound
$\ell_+(H)\le |V(H)|-2$ give $\ell_+(H)=5$. The displayed mixed
sequence attains the rank bound $\ell_\pm(H)=3$.
\end{proof}

\subsection{A parity classification for clique blow-ups of a path}

Let $B(a_1,\ldots,a_5)$ be obtained from a five-vertex path by replacing
vertex $i$ with a clique of size $a_i\ge1$ and joining consecutive cliques
completely. Put $O=\{i:a_i\ \text{is odd}\}$, $F=P_5[O]$, and
$p=\sum_i\lfloor a_i/2\rfloor$.

\begin{theorem}\label{thm:p5-blowup}
The graph $B(a_1,\ldots,a_5)$ benefits from backtracking if and only if
all five sizes are odd. In that case
$(\ell_+,\ell_\pm)=(p+4,p+2)$. Otherwise both lengths equal $p+|E(F)|$.
\end{theorem}

\begin{proof}
Two vertices of one clique are adjacent with identical neighbors outside
the pair. A forward reflection on that pair selects all common neighbors
and isolates both. Repeating this $p$ times leaves $F$ and isolated
vertices. In particular $|E(B)|\equiv p+|E(F)|\pmod2$.

For the adjacency matrix of $B$, the two row equations in any clique
force the coordinates of a kernel vector to agree on that clique. Write
$z_i$ for their common value. The equation at clique $i$ is
\[
   (a_i-1)z_i+\sum_{j:\,|i-j|=1}a_jz_j=0\quad\text{in }\mathbb F_2.
\]
For $i\in O$ these are the kernel equations of $F$. For $i\notin O$
they determine $z_i$ uniquely from the odd-clique coordinates. Thus
$\operatorname{rank} A_B=2p+\operatorname{rank} A_F$.

If $O$ is proper, $F$ has at most four vertices in path components. On a
path with $t$ vertices the adjacency rank is $2\lfloor t/2\rfloor$, as is
seen from the kernel equations starting at an endpoint. Consequently
$|E(F)|-\operatorname{rank}(A_F)/2$ is either zero or one. The rank bound
rounded up to the parity of $|E(B)|$ is therefore $p+|E(F)|$. It is attained
by the peeling sequence followed by deleting every remaining edge.

If all five sizes are odd, the rank bound is $p+2$. Peeling and then
using the two-move shortcut for $P_5$ attains it for mixed moves. The
vector that is $1$ on cliques $1,3,5$ and zero on cliques $2,4$ spans the
kernel. The refined blocks of Proposition~\ref{prop:kernel-partition}
are the five cliques. Consecutive cliques have an odd number of edges
between them, excluding a forward sequence of length $p+2$. Parity then
forces at least $p+4$, which is attained by the peeling sequence followed
by four direct edge deletions.
\end{proof}

\begin{corollary}\label{cor:fo-obstruction}
No first-order sentence in the language of adjacency and equality
characterizes backtracking advantage, even on connected graphs.
There are arbitrarily large pairs with the same order, degree sequence,
binary adjacency rank, and first-order theory up to any fixed quantifier
depth, for which backtracking behaves differently.
\end{corollary}

\begin{proof}
Take the size vectors $(1,1,1,1,3)$ and $(1,1,2,1,2)$ and multiply both
by any positive odd integer $t$. The two graphs have $7t$ vertices and
binary adjacency rank $7t-1$. For $t=1$ both degree sequences are
$(1,2,2,3,3,3,4)$. Scaling each clique size by $t$ replaces each degree
$d$ by $t(d+1)-1$, repeated $t$ times. Theorem~\ref{thm:p5-blowup} gives
advantage in the first family and equality of the lengths in the second.

For quantifier depth $r$, choose $t\ge r$. In an $r$-round
Ehrenfeucht--Fra\"iss\'e game, whenever a vertex is chosen in some clique,
match it in the corresponding clique, reusing its partner if the chosen
vertex has appeared before and choosing an unused vertex otherwise.
Each clique has enough vertices, and the resulting partial map always
preserves equality and adjacency. Thus no sentence of quantifier depth
$r$ separates the two graphs.
\end{proof}

\subsection{Unbounded alternation under induced extensions}

\begin{proposition}\label{prop:alternation}
Every nonempty connected graph has a connected induced supergraph with
backtracking advantage and a connected induced supergraph without it.
Consequently backtracking advantage is not a finite Boolean combination
of properties monotone under minors, under subgraphs, or under induced
subgraphs, even restricted to connected graphs.
\end{proposition}

\begin{proof}
For the first extension, attach a path of $5(\beta(G)+1)$ new vertices by
a single bridge. The cyclomatic number stays $\beta(G)$, while the new
part contains $\beta(G)+1$ disjoint copies of $P_5$ as a subgraph. Mixed
saving is at least $\beta(G)+1$ and forward saving is at most $\beta(G)$.

For the second extension, replace every vertex of $G$ with two adjacent
twins, joining pairs completely wherever the original vertices were
adjacent. A forward reflection on each pair isolates both its vertices,
so the forward length is at most $|V(G)|$. The adjacency matrix is
invertible over $\mathbb F_2$: the equations from each twin pair force
its two coordinates equal, whereupon all contributions from other pairs
cancel and its own coordinate must be zero. The rank bound then gives
both lengths equal to $|V(G)|$. Each extension contains an induced copy
of $G$ and preserves connectedness.

Iterating produces a chain of connected graphs under induced containment
on which advantage alternates indefinitely. Each containment relation in
the statement holds along that chain. A property monotone in any of the
specified orders can change its truth value at most once along it. Any
fixed finite Boolean combination therefore eventually stabilizes.
\end{proof}

\section{A constructive classification by minors}\label{sec:minor-criterion}

Write $F\preceq G$ for minor containment and $\uparrow\mathcal B$ for the
graphs containing a minor from a family $\mathcal B$. For a finite family,
$\min_{\preceq}\mathcal B$ retains one representative of each isomorphism
type that is minor-minimal within the family. This section gives finite families
from which the answer can be read by minor containment. The direct families
depend only on the saving level. The mixed families also have a bound on
the saving still required during a certificate. This bound can be computed
from the order of the input graph.

\subsection{Small witnesses for one-step predecessors}

Let $\operatorname{Pre}^{+}_{r}(F)$ consist of graphs from which one forward
reflection with at least $r$ selected common neighbors produces a graph
containing $F$ as a minor. Let $\operatorname{Pre}^{-}_{r}(F)$ consist of
graphs from which one inverse reflection produces a graph containing $F$
as a minor, with at most $r$ selected vertices initially adjacent to neither
pivot endpoint. Define
\[
 M(F,a)=|V(F)|+2|E(F)|+a+2,
 \qquad
 b(F,a)=4M(F,a)+2|E(F)|.
\]

\begin{lemma}\label{lem:small-predecessor}
Every graph in $\operatorname{Pre}^{+}_{r}(F)$ has a minor of order at most
$b(F,r)$ in the same set. Every graph in $\operatorname{Pre}^{-}_{r}(F)$ has
a minor of order at most $b(F,0)$ in the same set.
\end{lemma}

\begin{proof}
Fix a witnessing reflection $G\to H$ with pivot $uv$. In the forward case
mark $r$ selected common neighbors, and in the inverse case make no such
marks. Fix a minor model of $F$ in $H$, represented by disjoint connected
branch sets and a single connector edge for each edge of $F$. Mark one
vertex in each branch set and the endpoints of all connectors. Mark $u,v$
as well, whether or not they belong to a branch set. There are at most
$M=M(F,r)$ marks in the forward case and $M=M(F,0)$ in the inverse case.

In each branch set take a minimal tree joining its marked vertices. Let
$Q$ be the union of these trees and the selected connectors. Protect all
marks, the vertices of tree degree at least three, and every vertex
adjacent to $u$ or $v$ in $Q$. The number of tree branching vertices is at
most $M$, since each tree leaf is marked. The tree degree of either pivot
is at most $M$, and its connector degree is at most $|E(F)|$. At most
$4M+2|E(F)|$ vertices are therefore protected.

In $G$ retain the vertices of $Q$ and all protected vertices. Retain the
original pivot bit and the original bits from each pivot to each protected
vertex. Away from the pivots retain the edges of $Q$ and delete the
remaining edges. These retained nonpivot edges belong to $G$, because the
reflection does not alter them. Each unprotected vertex now lies internally
on a degree-two chain in a branch tree and has no adjacency to the pivots.
Suppress these vertices by contracting within each chain, without merging
protected vertices. This can be done without contracting into a pivot,
since any neighbor of a pivot in $Q$ is protected. The contractions leave
the prescribed pivot bits unchanged because a suppressed vertex had no
adjacency to either pivot.

On the resulting minor use the same pivot and those original extras that
are protected. Their incident pivot bits agree with the original bits, so
the move is legal. In the forward case all $r$ marked common neighbors
remain selected. In the inverse case the number of selected vertices
with two absent incident edges can only decrease. The new graph contains
the compressed branch trees and their connectors. In particular, every
edge of $Q$ incident to a pivot is restored exactly where needed by the
prescribed bits. This yields the same minor model of $F$ on the compressed
branch sets, establishing both bounds.
\end{proof}

Define $P^+_r(F)$ by enumerating the graphs of order at most $b(F,r)$,
retaining those in $\operatorname{Pre}^+_r(F)$, and then applying
$\min_{\preceq}$. Define $P^-_r(F)$ in the same way using $b(F,0)$ and
$\operatorname{Pre}^-_r(F)$. These are finite computations. Membership
in the predecessor sets only tests a single reflection, and minor
containment can be tested by enumerating disjoint connected branch sets.
Lemma~\ref{lem:small-predecessor} gives
\[
     \uparrow P^{\pm}_r(F)=\uparrow\operatorname{Pre}^{\pm}_r(F),
\]
with the superscript here standing for either choice of direction.
Apply $P^+_r$ and $P^-_r$ to finite families by taking the union of their
values on the members.

\subsection{Saturation of the finite families}

Give a reflection from $G$ to $H$ weight
$w=(|E(G)|-|E(H)|-1)/2$. A forward move with $r$ selected common neighbors
has weight $r$. An inverse move with $r$ selected vertices initially
adjacent to neither pivot endpoint has weight $-1-r$. A certificate for
initial demand $d\ge1$ is a sequence of legal moves that ends as soon as
the total weight reaches at least $d$. The remaining demand is $d$ minus
the total so far. For an integer $K\ge d$, call the certificate bounded
by $K$ if no remaining demand exceeds $K$. An initial demand of zero or
less needs no moves.

For example, on the path $a,b,c,d,e$ take the inverse move on $ae$ with
extras $\{b,c\}$. It produces the book with spine $ce$ and pages $a,b,d$.
The extra $b$ transfers one edge and the extra $c$ creates two. The second
move clears the book with its three pages selected. Thus the demands,
starting at one, evolve as follows:
\[
\underbrace{P_5}_{\text{demand }1}
\xrightarrow[\text{weight }-2]{\text{inverse on }ae}
\underbrace{K_2\vee\overline K_3}_{\text{demand }3}
\xrightarrow[\text{weight }3]{\text{forward on }ce}
\underbrace{\overline K_5}_{\text{demand }0}.
\]
The intermediate demand records the extra saving the first move must
recover before the sequence becomes beneficial.

Reducing the initial demand preserves the existence of a certificate
bounded by $K$, since one can use the same moves and stop sooner. The
graphs with a certificate at a fixed demand are closed upwards under
minors. Indeed the simulation in Proposition~\ref{prop:minor-saving}
realizes every minor reduction with weight zero, leaving some vertices
isolated. The certificate on the smaller graph can then be performed on
the same vertex set by leaving those vertices alone.

For each $d=1,\ldots,K$, start a family $\mathcal B_d$ with the book
$K_2\vee\overline K_d$. Perform the following simultaneous update, using
the old families on the right:
\[
 \mathcal B_d\ \longleftarrow\ \min_{\preceq}\left(
 \mathcal B_d
 \cup \bigcup_{i=1}^{d} P^+_{d-i}(\mathcal B_i)
 \cup \bigcup_{i=d+1}^{K} P^-_{i-d-1}(\mathcal B_i)
 \right).
 \tag{*}\label{eq:minor-saturation}
\]
For the direct version omit the last union. Stop when all families agree
up to isomorphism with the previous round. Denote the two resulting
families by $\mathcal B^{\pm}_{d,K}$ and $\mathcal B^+_{d,K}$.

\begin{proposition}\label{prop:minor-saturation}
The update terminates. Its resulting families detect, by minor
containment, exactly the graphs with the respective certificates bounded
by $K$.
\end{proposition}

\begin{proof}
Each upward closure only increases. An infinite strictly increasing chain
of upward-closed sets in the minor order would give an infinite sequence
of graphs with no earlier member a minor of a later one: at each increase
choose a graph in the new set that was not in the old set. This contradicts
the graph minor theorem~\cite{RobertsonSeymour}. There are only $K$
coordinates, so the update must stop.

The book seed has a one-move forward certificate of weight $d$. Every
forward term in the update gives a first move with weight at least $d-i$,
so the remaining demand is at most $i$. Every inverse term gives a first
move with weight at least $d-i$, by its upper bound on the number of
selected vertices initially adjacent to neither endpoint. In either case
the new demand is at most $i\le K$. After the step use the corresponding
certificate, reducing its demand if needed. Use the zero-weight minor
prefix wherever an upward closure is taken. This proves soundness in
every round.

Conversely, follow any certificate up to achievement of the demand. If
its first move already achieves the demand, it is forward and its pivot
and $d$ selected common neighbors give a book subgraph. Otherwise let
$i\in\{1,\ldots,K\}$ be the remaining demand after the first move. The
suffix is a shorter certificate at level $i$. By induction on the number
of moves its initial graph lies in the corresponding upward closure at
stabilization. The original graph lies in the appropriate predecessor
closure in~\eqref{eq:minor-saturation} by the exact value of the first
move's weight. This proves completeness.
\end{proof}

\subsection{Reading the answer from the input graph}

\begin{theorem}[Explicit minor criterion for backtracking]\label{thm:constructive-minors}
For a graph $G$ of order $n$ put $K_n=\lfloor\binom n2/2\rfloor$. If
$K_n=0$, backtracking gives no advantage. Otherwise $G$ benefits from
backtracking if and only if for some
$1\le d\le\min\{K_n,\beta(G)+1\}$ both of the following hold:
\begin{enumerate}
\item $G$ contains a graph from $\mathcal B^\pm_{d,K_n}$ as a minor;
\item $G$ contains no graph from $\mathcal B^+_{d,d}$ as a minor.
\end{enumerate}
All the families in this test are generated by~\eqref{eq:minor-saturation}
and the explicit one-step bound above. They can be generated independently
of the edges of the input graph. The test on the input uses its order,
cyclomatic number, and minor containment.
\end{theorem}

\begin{proof}
Any certificate at demand $d$ extends to an emptying sequence by deleting
all remaining edges individually, with weight zero. It therefore implies
saving at least $d$. Conversely, let a shortest emptying sequence have
length $k$ and initial edge count $m$, and suppose $s_*(G)\ge d$. After
$t$ moves with $m_t$ edges remaining, the remaining demand is
\[
 d-\frac{m-m_t-t}{2}
 \ \le\ \frac{m_t-(k-t)}{2}
 \ \le\ \frac{1}{2}\binom n2.
\]
The first inequality uses $d\le(m-k)/2$, and the second uses the fixed
vertex set. The demand is integral and at the end is at most zero, so
truncating gives a certificate bounded by $K_n$. In the forward case
weights are nonnegative, so a forward certificate is already bounded
by its own initial demand $d$. Proposition~\ref{prop:minor-saturation}
therefore identifies the two conditions with $s_\pm(G)\ge d>s_+(G)$.
If the savings differ, $d=s_+(G)+1$ lies in the required range because
$s_+(G)\le\beta(G)$ and $s_\pm(G)\le K_n$. This also handles $K_n=0$.
\end{proof}

Setting $\mathcal B_d=\emptyset$ whenever $d>K$ gives the trivial case
$K=0$ without an iteration. If the criterion is only to be applied to
graphs of order at most $N$, the predecessor enumeration may also be
restricted to order at most $N$. Lemma~\ref{lem:small-predecessor} works
unchanged on this restricted universe, since its witness is a minor of
the initial graph. The bounds provide termination but can make the
precomputation large. In particular the theorem does not require the
unrestricted mixed bases at a level to stabilize at a bound depending
only on that level.

\section{Finite obstructions through length nine}\label{sec:verification}

Here we use incompatible to mean that the inversion graphs are isomorphic
but the statistic differs. The finite data illustrate how these
constraints enter before passing to the infinite construction.

An obstructed principal ideal contains two incompatible permutations. We
count it as a minimal single obstruction when no proper subpattern generates
an obstructed principal ideal. A pair $(p,q)$ with unimpeded principal ideals
is a minimal co-occurrence obstruction if $p,q$ are incompatible and
$\downarrow p\cup\downarrow q$ contains no smaller incompatible pair. Since the
only permutations of length $|p|=|q|$ in that union are $p,q$, these tests
give exactly the minimal forbidden singletons and forbidden pairs under
pattern containment. In implementing the tests, a lower pair with both
endpoints individually unobstructed is retained for subsequent levels,
including when it has a smaller incompatibility in its union.

\[
\begin{array}{rr@{\quad}rrr@{\quad}rrr}
\toprule
&&\multicolumn{3}{c}{\text{Cycle count}} &\multicolumn{3}{c}{\text{Cycle type}}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
n&|\Av_n(4231)|&\text{Pairs}&\text{Skew}&\text{Singles}
 &\text{Pairs}&\text{Skew}&\text{Singles}\\
\midrule
6&513&4&4&0&28&12&0\\
7&2762&24&8&8&0&0&28\\
8&15793&40&40&20&80&32&52\\
9&94776&48&32&42&0&0&110\\
\bottomrule
\end{array}
\]
There are no obstructions below length six. No minimal pair is a direct-sum
pair. Indeed, the connected components of an inversion graph are the
inversion graphs of the corresponding direct-sum factors. If the total cycle
types or counts differ across two direct sums with isomorphic graphs, one of
the matched factors already gives a smaller incompatibility. In particular,
the difference between the pair and skew columns counts pairs whose graph
and complement are both connected.

The skew-sum branch has a simple structural restriction. Suppose
$p=a_1\ominus\cdots\ominus a_r\in\Av(4231)$, with $r\ge 2$ and all factors
skew-indecomposable. Then $a_1$ avoids $312$, $a_r$ avoids $231$, and each
interior factor is a singleton. A $312$ in the first factor would extend
with any later entry to $4231$, and a $231$ in the last factor would extend
with any earlier entry. An interior factor with an increasing pair would
give the middle two entries of $4231$, using one entry on each side. Hence
each interior factor is decreasing, and its skew indecomposability forces
it to be a singleton. The enumeration also detects minimal obstructions
outside this branch.

\begin{samepage}
\paragraph{Reproduction.}
Run the following commands in the directory containing the source files.
The C++ program enumerates permutations through length nine and computes an
exact canonical encoding of each inversion graph. The Python scripts require
Python~3.9 or later and use only the standard library.
\begin{verbatim}
c++ -std=c++20 -O3 explore.cpp -o /tmp/mtv-4231-explore
/tmp/mtv-4231-explore 9 > collisions.tsv 2> counts.tsv
python3 -B minimal.py > minimal-counts.txt
python3 -B switches.py > switches.txt
python3 -B verify_switches.py
python3 -B verify_continuum_audit.py
python3 -B verify_unicyclic.py
python3 -B verify_matching_criterion.py
python3 -B verify_minor_criterion.py
\end{verbatim}
The verification scripts run independently of the enumeration and its
output files. They check the finite switch catalogue and the separation
witness in Section~\ref{sec:continuum} using exact graph isomorphism, the
explicit legal sequences in Section~\ref{sec:unicyclic}, the matching
construction in Section~\ref{sec:matching}, and the minor classification
of Section~\ref{sec:minor-criterion} against direct distance calculations
on small graphs.
\end{samepage}


\begin{thebibliography}{9}
\bibitem{Aguilera} A.~Aguilera,
\emph{Cycle type is an inversion-graph invariant for Av(3421, 4312)},
Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24618754}{10.5281/zenodo.24618754}.

\bibitem{MTV} S.~Mandrick, B.~E.~Tenner, and V.~Vatter,
\emph{Reflections in graphs},
\href{https://arxiv.org/abs/2611.33575}{arXiv:2611.33575} (2026).

\bibitem{Tutte} W.~T. Tutte,
\emph{The factorization of linear graphs},
J. London Math. Soc. \textbf{22} (1947), 107--111.
\href{https://doi.org/10.1112/jlms/s1-22.2.107}{doi:10.1112/jlms/s1-22.2.107}.

\bibitem{Edmonds} J.~Edmonds,
\emph{Paths, trees, and flowers},
Canad. J. Math. \textbf{17} (1965), 449--467.
\href{https://doi.org/10.4153/CJM-1965-045-4}{doi:10.4153/CJM-1965-045-4}.

\bibitem{RobertsonSeymour} N.~Robertson and P.~D. Seymour,
\emph{Graph minors. XX. Wagner's conjecture},
J. Combin. Theory Ser. B \textbf{92} (2004), 325--357.
\href{https://doi.org/10.1016/j.jctb.2004.08.001}{doi:10.1016/j.jctb.2004.08.001}.

\bibitem{Higman} G.~Higman,
\emph{Ordering by divisibility in abstract algebras},
Proc. London Math. Soc. \textbf{2} (1952), 326--336.
\href{https://doi.org/10.1112/plms/s3-2.1.326}{doi:10.1112/plms/s3-2.1.326}.
\end{thebibliography}
\end{document}